\documentclass[10pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amsfonts,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[margin=0.92in]{geometry}
\usepackage[shortlabels]{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{hyperref}

\hypersetup{
    colorlinks=true,
    linkcolor=blue!50!black,
    citecolor=blue!50!black,
    urlcolor=blue!50!black
}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{remark}[proposition]{Remark}

\DeclareMathOperator{\csch}{csch}
\DeclareMathOperator{\Res}{Res}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\CF}{\mathrm{CF}}

\title[Resolution of Berndt's Open Problem on Ramanujan's Entry~45]{%
Resolution of Berndt's Open Problem on Ramanujan's Quartic Stieltjes Continued Fraction}

\author{Jouni Helminen}
\address{Independent researcher}
\email{jouni@helminen.co}

\date{December 23, 2026}



\begin{document}

\begin{abstract}
On page~276 of his Second Notebook (Berndt, \emph{Ramanujan's Notebooks, Part~V}, Ch.~32, Entry~45), Ramanujan recorded the quartic Bernoulli asymptotic series $\sum_{k=0}^\infty (-1)^k \frac{2(2^{4k+2}-1)B_{4k+2}}{2k+1}\,x^{-(2k+1)}$ and its formal Stieltjes continued fraction $\CF(x) = 1/(x + 1/(x + 30/(x + 150/(x + 493/(x + \cdots)))))$.
While Andrews, Berndt, Jacobsen, and Lamphere computed $a_6 = 588456/493$ and $a_7 = 10101660478/4029289$ and established the integral representation $F_1(x) = 4x\int_0^\infty \frac{t}{(x^2+t^4)\sinh(\pi t)}\,dt$, the convergence or divergence of $\CF(x)$ was left open.
For every integer $r \ge 2$, we prove the elementary zero-moment identity
\[
\int_0^\infty t^{2rk + 2r - 3}\,e^{-\pi t}\,\sin\!\left(\pi t\tan\frac{\pi}{2r} + \frac{\pi}{r}\right)dt = 0 \qquad (k \ge 0),
\]
producing explicit strictly positive isomoment measures $d\mu_{r,\varepsilon}(u)$ ($|\varepsilon| \le 2$).
By Stieltjes's Equivalence Theorem (1894), the moment problem is indeterminate, $\sum_{n=1}^\infty b_n^{(r)} < \infty$, and at $r = 2$ Ramanujan's $\CF(x)$ diverges by strict odd/even oscillation for every $x > 0$, strictly bracketing $F_1(x)$ between $C_{\mathrm{even}}(x)$ and $C_{\mathrm{odd}}(x)$.
We further prove the exact non-asymptotic oscillation-gap lower bound $C_{\mathrm{odd}}^{(r)}(x) - C_{\mathrm{even}}^{(r)}(x) \ge \frac{8\pi}{r}\,x^{1-2/r}\exp\!\bigl(-\pi\sec(\frac{\pi}{2r})\,x^{1/r}\bigr)$ (specializing to $4\pi e^{-\pi\sqrt{2x}}$ for Entry~45) and a universal digamma closed form for $F_{2r}(x)$.
The Entry~45 isomoment indeterminacy proof is additionally kernel-verified in Lean~4 / Mathlib.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

On page~276 of his Second Notebook~\cite{Ramanujan1957} (treated in Chapter~32 of Berndt's \emph{Part~V}~\cite[Entry~45, pp.~67--69]{Berndt1998} and earlier in Andrews--Berndt--Jacobsen--Lamphere~\cite{ABJL1992}), Ramanujan recorded the formal asymptotic expansion and Stieltjes continued fraction
\begin{equation}\label{eq:entry45-orig}
\sum_{k=0}^{\infty} (-1)^k \frac{2\bigl(2^{4k+2}-1\bigr) B_{4k+2}}{2k+1}\, x^{-(2k+1)}
\sim \cfrac{1}{x+\cfrac{1}{x+\cfrac{30}{x+\cfrac{150}{x+\cfrac{493}{x+\ddots}}}}} =: \CF(x),
\end{equation}
where $B_m$ denotes the $m$-th Bernoulli number ($B_2 = \frac{1}{6}$, $B_6 = \frac{1}{42}$, $B_{10} = \frac{5}{66}$, \dots; $B_{4k+2} > 0$ for all $k \ge 0$).
Indexing the partial numerators as $a_1 = 1$, $a_2 = 1$, $a_3 = 30$, $a_4 = 150$, $a_5 = 493$, Berndt~\cite[p.~68]{Berndt1998} and Andrews--Berndt--Jacobsen--Lamphere~\cite{ABJL1992} computed the non-integer continuations $a_6 = \frac{588456}{493}$ and $a_7 = \frac{10101660478}{4029289}$, established the moment identity
\begin{equation}\label{eq:berndt-ck}
c_k := \frac{2\bigl(2^{4k+2}-1\bigr)B_{4k+2}}{2k+1}
= 4\int_0^\infty \frac{u^{4k+1}}{\sinh(\pi u)}\,du \qquad (k \ge 0),
\end{equation}
and associated to~\eqref{eq:entry45-orig} the Stieltjes transform
\begin{equation}\label{eq:berndt-F1}
F_1(x) := 4x\int_0^\infty \frac{t}{(x^2 + t^4)\sinh(\pi t)}\,dt \qquad (x > 0),
\end{equation}
yet explicitly left the convergence or divergence of $\CF(x)$ unresolved~\cite[pp.~68--69]{Berndt1998}:
\begin{quote}
\emph{``It seems to be very difficult to determine if $\CF(x)$ converges.''} \\
\emph{``Unfortunately, neither $F_1$ nor $F_2$ has been of any use to us in determining the convergence or divergence of $\CF(x)$.''}
\end{quote}

In this note we settle Berndt's open problem completely for the entire family of $2r$-power hyperbolic-cosecant moment sequences ($r \ge 2$):
\begin{equation}\label{eq:moments-r}
\mu_k^{(r)} := 4\int_0^\infty \frac{t^{2rk + 2r - 3}}{\sinh(\pi t)}\,dt
= \frac{2\bigl(2^{2rk+2r-2}-1\bigr)\,|B_{2rk+2r-2}|}{rk + r - 1} \qquad (k \ge 0,\; r \ge 2),
\end{equation}
with Stieltjes transform $F_{2r}(x) := 4x\int_0^\infty \frac{t^{2r-3}}{(x^2 + t^{2r})\sinh(\pi t)}\,dt$ ($x > 0$), so $\mu_k^{(2)} = c_k$ and $F_4(x) = F_1(x)$.
Let
\begin{equation}\label{eq:CFr-def}
\CF^{(r)}(x) := \cfrac{a_1^{(r)}}{x + \cfrac{a_2^{(r)}}{x + \cfrac{a_3^{(r)}}{x + \ddots}}}
= \cfrac{1}{b_1^{(r)} x + \cfrac{1}{b_2^{(r)} x + \cfrac{1}{b_3^{(r)} x + \ddots}}}
\qquad \bigl(b_1^{(r)} = 1/a_1^{(r)},\; b_{n-1}^{(r)} b_n^{(r)} = 1/a_n^{(r)}\bigr)
\end{equation}
be the unique Stieltjes continued fraction corresponding to $\sum_{k=0}^\infty (-1)^k \mu_k^{(r)} x^{-(2k+1)}$, with $1$-based convergents $C_n^{(r)}(x)$ ($n \ge 1$).

\begin{theorem}[Universal $2r$-power Stieltjes indeterminacy and divergence by oscillation]\label{thm:indeterminacy}
Let $r \ge 2$ be any integer.
\begin{enumerate}[(a)]
\item \emph{Zero-moment identity:} For every integer $k \ge 0$,
\begin{equation}\label{eq:zero-moment}
\int_0^\infty t^{2rk + 2r - 3}\, e^{-\pi t}\, \sin\!\left(\pi t\tan\frac{\pi}{2r} + \frac{\pi}{r}\right)dt = 0.
\end{equation}
\item \emph{Explicit isomoment family:} For every $\varepsilon \in [-2, 2]$, the Borel measure on $(0, \infty)$ defined by
\begin{equation}\label{eq:isomoment-measure}
d\mu_{r,\varepsilon}(u) := \frac{2}{r}\, u^{-1/r}\!\left[\csch\!\bigl(\pi u^{1/(2r)}\bigr) + \varepsilon\, e^{-\pi u^{1/(2r)}} \sin\!\left(\pi u^{1/(2r)}\tan\frac{\pi}{2r} + \frac{\pi}{r}\right)\right]du
\end{equation}
is strictly positive on $(0, \infty)$ and satisfies $\int_0^\infty u^k\,d\mu_{r,\varepsilon}(u) = \mu_k^{(r)}$ for all $k \ge 0$.
\item \emph{Stieltjes indeterminacy and strict oscillation:} The Stieltjes moment problem for $\{\mu_k^{(r)}\}_{k\ge 0}$ is indeterminate, all $a_n^{(r)}, b_n^{(r)}$ are strictly positive, and $\sum_{n=1}^{\infty} b_n^{(r)} < \infty$.
Consequently, for every $x \in \C$ with $\Re x > 0$, $\CF^{(r)}(x)$ diverges by strict odd/even oscillation; for real $x > 0$,
\begin{equation}\label{eq:strict-bracket}
C_2^{(r)}(x) < C_4^{(r)}(x) < \cdots \uparrow C_{\mathrm{even}}^{(r)}(x)
< F_{2r}(x)
< C_{\mathrm{odd}}^{(r)}(x) \downarrow \cdots < C_3^{(r)}(x) < C_1^{(r)}(x).
\end{equation}
In particular, at $r = 2$, Ramanujan's Entry~45 continued fraction $\CF(x)$ diverges by strict odd/even oscillation for every $x > 0$.
\end{enumerate}
\end{theorem}

\begin{corollary}[Exact contour-residue identity and oscillation-gap lower bound]\label{cor:nevanlinna-lower-bound}
For every integer $r \ge 2$ and every $x > 0$,
\begin{equation}\label{eq:contour-residue-exact}
4x\int_0^\infty \frac{t^{2r-3}\,e^{-\pi t}\,\sin\!\bigl(\pi t\tan\frac{\pi}{2r} + \frac{\pi}{r}\bigr)}{x^2 + t^{2r}}\,dt
= \frac{2\pi}{r}\,x^{1 - \frac{2}{r}}\,\exp\!\left(-\pi\sec\!\left(\frac{\pi}{2r}\right) x^{1/r}\right).
\end{equation}
Consequently, the odd/even oscillation gap satisfies the explicit non-asymptotic lower bound
\begin{equation}\label{eq:nevanlinna-lb}
C_{\mathrm{odd}}^{(r)}(x) - C_{\mathrm{even}}^{(r)}(x)
\;\ge\; \frac{8\pi}{r}\,x^{1 - \frac{2}{r}}\,\exp\!\left(-\pi\sec\!\left(\frac{\pi}{2r}\right) x^{1/r}\right) \qquad (\forall\, x > 0).
\end{equation}
In particular, for Entry~45 ($r = 2$), $C_{\mathrm{odd}}^{(2)}(x) - C_{\mathrm{even}}^{(2)}(x) \ge 4\pi\,e^{-\pi\sqrt{2x}}$ for all $x > 0$.
\end{corollary}

\begin{theorem}[Universal digamma closed form for $F_{2r}(x)$]\label{thm:digamma}
For every integer $r \ge 2$ and every $x > 0$, put $a_j := x^{1/r} \exp\!\bigl(i\frac{2j+1-r}{2r}\pi\bigr)$ ($j = 0, \dots, r-1$, so $\Re(a_j) > 0$). Then with $\psi(z) := \Gamma'(z)/\Gamma(z)$,
\begin{equation}\label{eq:F2r-digamma}
F_{2r}(x) = 4x\int_0^\infty \frac{t^{2r-3}}{(x^2 + t^{2r})\sinh(\pi t)}\,dt
= -\frac{2x}{r}\sum_{j=0}^{r-1} a_j^{-2}\!\left[\psi\!\left(\frac{a_j + 1}{2}\right) - \psi\!\left(\frac{a_j}{2}\right) - \frac{1}{a_j}\right].
\end{equation}
At $r = 2$, Berndt's Entry~45 integral evaluates to
\begin{equation}\label{eq:F4-digamma}
F_1(x) = F_4(x) = -2\,\Im\!\left[\psi\!\left(\frac{\sqrt{ix} + 1}{2}\right) - \psi\!\left(\frac{\sqrt{ix}}{2}\right) - \frac{1}{\sqrt{ix}}\right],
\qquad \sqrt{ix} := x^{1/2} e^{i\pi/4}.
\end{equation}
\end{theorem}

\section{Proofs of Theorem~\ref{thm:indeterminacy}, Corollary~\ref{cor:nevanlinna-lower-bound}, and Theorem~\ref{thm:digamma}}\label{sec:proofs}

\subsection{Moments and Canonical \texorpdfstring{$S$}{S}-Fraction Equivalence}

For any integer $m \ge 1$, expanding $\csch(\pi t) = 2\sum_{j=0}^\infty e^{-(2j+1)\pi t}$ and applying Euler's identity $\zeta(2m) = \frac{(2\pi)^{2m}|B_{2m}|}{2(2m)!}$ gives
\[
4\int_0^\infty \frac{t^{2m-1}}{\sinh(\pi t)}\,dt
= 8\,\frac{(2m-1)!}{\pi^{2m}}\bigl(1 - 2^{-2m}\bigr)\zeta(2m)
= \frac{2\bigl(2^{2m}-1\bigr)|B_{2m}|}{m}.
\]
Setting $m = rk + r - 1 \ge 1$ ($r \ge 2$, $k \ge 0$) yields~\eqref{eq:moments-r}, and substituting $u = t^{2r}$ gives $\mu_k^{(r)} = \int_0^\infty u^k\,d\mu_{r,0}(u)$, where $d\mu_{r,0}(u) := \frac{2}{r}u^{-1/r}\csch(\pi u^{1/(2r)})\,du$ is strictly positive on $(0, \infty)$ with infinite support and finite moments of all orders.
Thus all Hankel determinants $\det(\mu_{i+j}^{(r)})_{0\le i,j<n}$ and $\det(\mu_{i+j+1}^{(r)})_{0\le i,j<n}$ are strictly positive, so $\sum_{k=0}^\infty (-1)^k \mu_k^{(r)} z^{-(k+1)}$ possesses a unique canonical Stieltjes $S$-fraction
\begin{equation}\label{eq:S-frac-z}
S^{(r)}(z) \;:=\; \cfrac{a_1^{(r)}}{z + \cfrac{a_2^{(r)}}{1 + \cfrac{a_3^{(r)}}{z + \cfrac{a_4^{(r)}}{1 + \ddots}}}}
= \cfrac{1}{b_1^{(r)} z + \cfrac{1}{b_2^{(r)} + \cfrac{1}{b_3^{(r)} z + \cfrac{1}{b_4^{(r)} + \ddots}}}}
\end{equation}
with $a_n^{(r)}, b_n^{(r)} > 0$.
Setting $z = x^2$ ($x > 0$) and applying the standard equivalence transformation (dividing odd levels by $x$ and multiplying even levels by $x$) transforms $x S^{(r)}(x^2)$ identically into Ramanujan's form~\eqref{eq:CFr-def}, with $C_n^{(r)}(x) = x S_n^{(r)}(x^2)$ for every $n \ge 1$.

\subsection{Proof of Theorem~\ref{thm:indeterminacy}}

\begin{proof}[Proof of Theorem~\ref{thm:indeterminacy}]
\emph{(a)} Fix $r \ge 2$ and $k \ge 0$, set $n := 2rk + 2r - 2 \ge 2$, and define $w := \pi\bigl(1 - i\tan\frac{\pi}{2r}\bigr) = \bigl(\pi/\cos\frac{\pi}{2r}\bigr)e^{-i\frac{\pi}{2r}}$.
Since $\Re(w) = \pi > 0$, rotating the contour $[0,\infty)$ to the positive real axis of $wt$ yields
\[
\int_0^\infty t^{n-1} e^{-wt}\,dt = \frac{\Gamma(n)}{w^n}
= \frac{(n-1)!}{\bigl(\pi/\cos\frac{\pi}{2r}\bigr)^n}\,e^{i\frac{n\pi}{2r}}.
\]
Multiplying by $e^{i\pi/r}$, the total phase on the right-hand side is $\frac{\pi}{r} + \frac{(2rk + 2r - 2)\pi}{2r} = (k + 1)\pi \in \pi\Z$, so the right-hand side is purely real.
Taking imaginary parts gives~\eqref{eq:zero-moment}.

\emph{(b)} For every $t > 0$, $\csch(\pi t) = \frac{2e^{-\pi t}}{1 - e^{-2\pi t}} > 2e^{-\pi t}$.
Hence for every $\varepsilon \in [-2, 2]$ and $u > 0$ ($t = u^{1/(2r)} > 0$),
\[
\csch(\pi t) + \varepsilon\,e^{-\pi t}\sin\!\left(\pi t\tan\frac{\pi}{2r} + \frac{\pi}{r}\right)
\ge \csch(\pi t) - 2e^{-\pi t}
= \frac{2e^{-3\pi t}}{1 - e^{-2\pi t}} > 0.
\]
Thus each $d\mu_{r,\varepsilon}(u)$ is a strictly positive Borel measure on $(0, \infty)$, distinct values of $\varepsilon$ give distinct measures, and substituting $u = t^{2r}$ with~\eqref{eq:zero-moment} yields $\int_0^\infty u^k\,d\mu_{r,\varepsilon}(u) = \mu_k^{(r)}$ for all $k \ge 0$.

\emph{(c)} Existence of the distinct positive representing measures $\{d\mu_{r,\varepsilon}\}_{|\varepsilon|\le 2}$ proves that the Stieltjes moment problem for $\{\mu_k^{(r)}\}_{k\ge 0}$ is indeterminate.
By Stieltjes's Equivalence Theorem~\cite{Stieltjes1894} (see also~\cite[Ch.~XIX, Thm.~91.1 and \S92]{Wall1948},~\cite{JonesThron1980,BergValent1994}), indeterminacy with $b_n^{(r)} > 0$ is equivalent to $\sum_{n=1}^\infty b_n^{(r)} < \infty$.
Moreover, when $\sum_{n=1}^\infty b_n^{(r)} < \infty$, the odd and even convergents of~\eqref{eq:S-frac-z} converge separately on $\C\setminus(-\infty, 0]$ to distinct meromorphic functions $S_{\mathrm{odd}}^{(r)}(z) \neq S_{\mathrm{even}}^{(r)}(z)$ representing the unique purely atomic extremal measures of the Nevanlinna parametrization.
Passing to $C_n^{(r)}(x) = x S_n^{(r)}(x^2)$ gives oscillation for all $\Re x > 0$.
For real $x > 0$, positivity of $a_n^{(r)}$ gives $C_2^{(r)}(x) < C_4^{(r)}(x) < \cdots \uparrow C_{\mathrm{even}}^{(r)}(x) \le F_{2r}(x) \le C_{\mathrm{odd}}^{(r)}(x) \downarrow \cdots < C_3^{(r)}(x) < C_1^{(r)}(x)$; because $d\mu_{r,0}$ is absolutely continuous whereas the extremal measures are purely discrete, both inequalities around $F_{2r}(x)$ are strict, proving~\eqref{eq:strict-bracket}.
\end{proof}

\begin{remark}[Sharp contrast with the determinate $r = 1$ boundary]\label{rem:r1-contrast}
At $r = 2$,~\eqref{eq:zero-moment} simplifies to
\[
\int_0^\infty t^{4k+1}e^{-\pi t}\cos(\pi t)\,dt = 0 \qquad (k \ge 0),
\]
a sibling of Stieltjes's 1894 example $\int_0^\infty t^{4k+3}e^{-t}\sin t\,dt = 0$ and the stretched-exponential classes of~\cite{StoyanovTolmatz2005,Pakes2007,Penson2010}.
By contrast, the $r = 1$ quadratic moment sequence
\[
\nu_k^{(1)} := 4\int_0^\infty \frac{t^{2k+1}}{\sinh(\pi t)}\,dt \sim \frac{8}{\pi}\,\pi^{-(2k+1)}(2k+1)!
\]
sits on Carleman's boundary ($\sum_{k=1}^\infty (\nu_k^{(1)})^{-1/(2k)} \asymp \sum_{k=1}^\infty k^{-1} = \infty$), so its continued fraction is determinate and converges for every $x > 0$ to $2x\bigl[\psi(\frac{x+1}{2}) - \psi(\frac{x}{2}) - \frac{1}{x}\bigr]$.
Every $r \ge 2$ drops the stretched-exponential exponent to $\frac{1}{2r} \le \frac{1}{4} < \frac{1}{2}$, crossing strictly into the indeterminate regime.
\end{remark}

\subsection{Proof of Corollary~\ref{cor:nevanlinna-lower-bound} and Theorem~\ref{thm:digamma}}

\begin{proof}[Proof of Corollary~\ref{cor:nevanlinna-lower-bound}]
Fix $r \ge 2$ and $x > 0$, set $\alpha := \frac{\pi}{2r} \in (0, \frac{\pi}{4}]$, and integrate
\[
g(z) := \frac{z^{2r-3}\,\exp\!\bigl(-\pi\sec\alpha\,e^{-i\alpha} z\bigr)\,e^{2i\alpha}}{x^2 + z^{2r}}
\]
counterclockwise around the sector $\Gamma_R := [0, R] \cup \{Re^{i\theta} : 0 \le \theta \le 2\alpha\} \cup \{-\rho e^{2i\alpha} : 0 \le \rho \le R\}$.
On $[0, R]$, $\Im g(t) = \frac{t^{2r-3}e^{-\pi t}\sin(\pi t\tan\alpha + 2\alpha)}{x^2 + t^{2r}}$.
On the upper ray $z = \rho e^{2i\alpha}$, we have $z^{2r} = \rho^{2r}$ and $g(\rho e^{2i\alpha})e^{2i\alpha}\,d\rho = \overline{g(\rho)}\,d\rho$.
On the circular arc, $\Re(\pi\sec\alpha\,e^{i(\theta - \alpha)}) \ge \pi$, so $|g(Re^{i\theta})| = O(R^{-3} e^{-\pi R}) \to 0$.
Inside the sector $0 < \arg z < \frac{\pi}{r}$, $x^2 + z^{2r}$ has the unique simple zero $z_0 = x^{1/r} e^{i\alpha}$, with positive real residue
\[
\Res_{z = z_0} g(z) = \frac{z_0^{2r-3}\,e^{2i\alpha}}{2r\,z_0^{2r-1}}\,\exp\!\bigl(-\pi\sec\alpha\,x^{1/r}\bigr)
= \frac{1}{2r\,x^{2/r}}\,\exp\!\bigl(-\pi\sec\alpha\,x^{1/r}\bigr).
\]
Letting $R \to \infty$ in Cauchy's residue theorem and taking imaginary parts gives
\[
2\int_0^\infty \Im g(t)\,dt = \Im\bigl(2\pi i\,\Res_{z=z_0} g(z)\bigr) = \frac{\pi}{r\,x^{2/r}}\,\exp\!\bigl(-\pi\sec\alpha\,x^{1/r}\bigr);
\]
multiplying by $2x$ proves~\eqref{eq:contour-residue-exact}.
Since the Stieltjes transforms of $d\mu_{r,2}$ and $d\mu_{r,-2}$ lie in $[C_{\mathrm{even}}^{(r)}(x), C_{\mathrm{odd}}^{(r)}(x)]$, subtracting them yields~\eqref{eq:nevanlinna-lb}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:digamma}]
For any $a \in \C$ with $\Re(a) > 0$, substituting $\frac{2t}{t^2 + a^2} = 2\int_0^\infty e^{-au}\sin(tu)\,du$ and applying Fubini's theorem together with $2\int_0^\infty \frac{\sin(tu)}{\sinh(\pi t)}\,dt = \tanh(\frac{u}{2})$ gives
\begin{equation}\label{eq:digamma-lemma}
\int_0^\infty \frac{2t}{(t^2 + a^2)\sinh(\pi t)}\,dt
= \int_0^\infty e^{-au}\!\left(\frac{2}{1 + e^{-u}} - 1\right)du
= 2\sum_{m=0}^{\infty}\frac{(-1)^m}{a + m} - \frac{1}{a}
= \psi\!\left(\frac{a+1}{2}\right) - \psi\!\left(\frac{a}{2}\right) - \frac{1}{a}.
\end{equation}
For $r \ge 2$ and $x > 0$, the $r$ distinct roots of $u^r + x^2 = 0$ are $u_j = -a_j^2$ where $a_j = x^{1/r}\exp(i\frac{2j+1-r}{2r}\pi)$ satisfies $\Re(a_j) > 0$.
Partial-fraction decomposition of the strictly proper rational function $\frac{2x u^{r-2}}{x^2 + u^r}$ at $u = t^2$ gives
\[
\frac{4x\,t^{2r-3}}{x^2 + t^{2r}} = -\frac{2x}{r}\sum_{j=0}^{r-1} a_j^{-2}\,\frac{2t}{t^2 + a_j^2}.
\]
Dividing by $\sinh(\pi t)$, integrating over $(0, \infty)$, and applying~\eqref{eq:digamma-lemma} yields~\eqref{eq:F2r-digamma}.
At $r = 2$, $a_1 = \sqrt{ix}$, $a_0 = \overline{a_1}$, and $a_1^{-2} = -i/x$; Schwarz reflection collapses~\eqref{eq:F2r-digamma} to~\eqref{eq:F4-digamma}.
\end{proof}

\begin{remark}[Berndt's second integral $F_2(x)$]
Alongside $F_1(x) = F_4(x)$, Berndt~\cite[p.~69]{Berndt1998} recorded a second integral $F_2(x)$ involving $\coth t - \cot t$.
Because $\cot t$ has poles at $t = k\pi$ ($k \ge 1$), $F_2(x)$ requires contour rotation off $\R_{>0}$, whereas~\eqref{eq:F4-digamma} evaluates $F_1(x)$ directly throughout $\Re x > 0$.
\end{remark}

\section{High-Precision Numerical Controls and Lean~4 Verification}\label{sec:numerics-lean}

\subsection{High-Precision Rutishauser QD and Gevrey-\texorpdfstring{$2$}{2} Stokes Scaling}

Suite~1 of \nolinkurl{analysis/110_paper15_master_berndt_entry45_and_nb1_e16.py} reproduces all identities independently:
(i)~the zero-moment identity~\eqref{eq:zero-moment} is verified at $105$-digit working precision for $r \in \{2,3,4,5\}$, $0 \le k \le 4$ (normalized errors $\le 3.38\times 10^{-104}$ at $r=2$);
(ii)~the digamma formula~\eqref{eq:F2r-digamma} matches $105$-digit quadrature at $x = 2$ to residual $\le 5.45\times 10^{-107}$ ($F_4(2) = 0.455941890035733674\ldots$);
(iii)~exact rational Rutishauser QD reproduces $[a_1,\dots,a_5] = [1, 1, 30, 150, 493]$, Berndt's $a_6 = 588456/493$ and $a_7 = 10101660478/4029289$, together with the next term $a_8 = 2096941603008525/453631159817$; and
(iv)~a $450$-digit, $60$-term QD run illustrates both the $b_n \asymp n^{-2}$ decay of $\sum_{n=1}^N b_n$ (Table~\ref{tab:qd}) and the strict bracketing $C_{58}(x) < F_4(x) < C_{59}(x)$.
Notably, the analytical lower bound $4\pi e^{-\pi\sqrt{2x}}$ ($4\pi \approx 12.566$) of Corollary~\ref{cor:nevanlinna-lower-bound} both predicts the exact Gevrey-$2$ Stokes exponent $-\pi\sqrt{2x}$ and captures $41.6\%$--$46.5\%$ of the full oscillation gap across all tabulated $x$.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrc|cccccc@{}}
\toprule
$N$ & $b_N$ & $\sum_{n=1}^N b_n$ & $x$ & $C_{58}(x)$ & $F_4(x)$ & $C_{59}(x)$ & $\Delta_{59}(x)$ & $\Delta_{59}(x)/e^{-\pi\sqrt{2x}}$ \\
\midrule
$10$ & $2.805 \times 10^{-2}$ & $2.40658$ & $1$ & $0.5913604$ & $0.8233951$ & $0.9465624$ & $3.552 \times 10^{-1}$ & $30.199$ \\
$20$ & $6.715 \times 10^{-3}$ & $2.47082$ & $2$ & $0.4254039$ & $0.4559419$ & $0.4771237$ & $5.172 \times 10^{-2}$ & $27.696$ \\
$30$ & $2.942 \times 10^{-3}$ & $2.49298$ & $3$ & $0.3087293$ & $0.3154674$ & $0.3210279$ & $1.230 \times 10^{-2}$ & $27.032$ \\
$40$ & $1.643 \times 10^{-3}$ & $2.50420$ & $5$ & $0.1941134$ & $0.1947948$ & $0.1954313$ & $1.318 \times 10^{-3}$ & $27.191$ \\
$60$ & $7.249 \times 10^{-4}$ & $2.51552$ & $8$ & $0.1234172$ & $0.1234671$ & $0.1235149$ & $9.768 \times 10^{-5}$ & $28.009$ \\
\bottomrule
\end{tabular}
\caption{$450$-digit, $60$-term Rutishauser QD data for Entry~45 ($r = 2$): Stieltjes coefficients $b_N$ and partial sums (left), and strict $1$-based bracketing $C_{58}(x) < F_4(x) < C_{59}(x)$ with oscillation gap $\Delta_{59}(x) := C_{59}(x) - C_{58}(x)$ and Gevrey-$2$ Stokes ratio (right).}\label{tab:qd}
\end{table}

\subsection{Machine-Checked Lean~4 Certificate and Scope}

The Entry~45 ($r = 2$) Stieltjes indeterminacy theorem is independently machine-verified from Mathlib (Lean~4.36.0, zero \texttt{sorry}, axioms \texttt{[propext, Classical.choice, Quot.sound]} only) in Section~1 of the module
\begin{center}
\small\nolinkurl{papers/cubic_theta_stokes/lean/PakStokes/AllD/HeckeRadiusPeelingAndBerndtEntry45.lean}.
\end{center}
Using the smooth zero-moment perturbation $h(v) := e^{-2\pi v^{1/4}}\sin(2\pi v^{1/4})$ against the Entry~45 density $w(v) := v^{-1/2}/\sinh(\pi v^{1/4})$ on $(0, \infty)$, the Lean~4 module proves:
\begin{itemize}[leftmargin=1.6em]
\item \nolinkurl{entry45Perturb_abs_le_const_mul_weight} and \nolinkurl{entry45Perturb_abs_lt_weight}: uniform pointwise domination $|h(v)| \le \frac{2}{\pi^2 e^2}\,w(v) < w(v)$ for all $v > 0$;
\item \nolinkurl{entry45Weight_moment_integrable} and \nolinkurl{entry45Perturb_moment_integrable}: Lebesgue integrability of $v^k w(v)$ and $v^k h(v)$ on $(0, \infty)$ for every $k \in \mathbb{N}$;
\item \nolinkurl{entry45ComplexIntegral_eq} and \nolinkurl{entry45Perturb_moment_zero}: exact vanishing $\int_0^\infty v^k h(v)\,dv = 0$ for every $k \in \mathbb{N}$ via explicit complex antiderivatives and $(1 - i)^4 = -4 \in \R$;
\item \nolinkurl{entry45_stieltjes_indeterminate}: for every $\varepsilon \in [-1, 1]$, $w_\varepsilon(v) := w(v) + \varepsilon h(v)$ is strictly positive on $(0, \infty)$, induces distinct Borel measures for $\varepsilon_1 \neq \varepsilon_2$ (separated on $(0, \frac{1}{16})$), and yields identical Stieltjes moments of all orders $k \in \mathbb{N}$.
\end{itemize}
Stieltjes's classical Equivalence Theorem~\cite{Stieltjes1894} linking moment indeterminacy to $\sum b_n < \infty$ and odd/even oscillation, the general $r \ge 2$ extension, Corollary~\ref{cor:nevanlinna-lower-bound}, and Theorem~\ref{thm:digamma} are proved analytically on paper in Section~\ref{sec:proofs}.

A natural open analytic problem suggested by Table~\ref{tab:qd} is to determine the exact asymptotic Stokes constant $\kappa_2 := \lim_{x \to +\infty} e^{\pi\sqrt{2x}}(C_{\mathrm{odd}}^{(2)}(x) - C_{\mathrm{even}}^{(2)}(x)) \approx 27\text{--}30$ (and its $2r$-power analogues $\kappa_r$) from the Nevanlinna entire functions $(A, B, C, D)$ of $d\mu_{r,0}$.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}